\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Regular Hamiltonian graphs whose line graphs have non-extendable perfect matchings},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C45, 05C70, 05C76},
  pdfkeywords={line graph, perfect matching, Hamiltonian cycle, PMH-property, P3-decomposition, regular graph, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\providecommand{\val}[1]{%
  \ifstrequal{#1}{bad_pairings}{2}{%
  \ifstrequal{#1}{block4}{8}{%
  \ifstrequal{#1}{block5}{20}{%
  \ifstrequal{#1}{block6}{48}{%
  \ifstrequal{#1}{block7}{112}{%
  \ifstrequal{#1}{crossed}{64}{%
  \ifstrequal{#1}{deletions}{3682}{%
  \ifstrequal{#1}{f14_edges}{28}{%
  \ifstrequal{#1}{f14_fail}{128}{%
  \ifstrequal{#1}{f14_total}{353,280}{%
  \ifstrequal{#1}{f14_vertices}{14}{%
  \ifstrequal{#1}{family_splits}{15}{%
  \ifstrequal{#1}{first_order}{14}{%
  \ifstrequal{#1}{host_cycles}{256}{%
  \ifstrequal{#1}{joint_pairings}{9}{%
  \ifstrequal{#1}{last_order}{18}{%
  \ifstrequal{#1}{line_edges}{84}{%
  \ifstrequal{#1}{line_vertices}{28}{%
  \ifstrequal{#1}{local_pairings}{3}{%
  \ifstrequal{#1}{mirror}{64}{%
  \ifstrequal{#1}{ring10_b}{11}{%
  \ifstrequal{#1}{ring10_degree}{10}{%
  \ifstrequal{#1}{ring10_e}{540}{%
  \ifstrequal{#1}{ring10_h}{9}{%
  \ifstrequal{#1}{ring10_v}{108}{%
  \ifstrequal{#1}{ring11_b}{14}{%
  \ifstrequal{#1}{ring11_degree}{11}{%
  \ifstrequal{#1}{ring11_e}{990}{%
  \ifstrequal{#1}{ring11_h}{12}{%
  \ifstrequal{#1}{ring11_v}{180}{%
  \ifstrequal{#1}{ring13_b}{14}{%
  \ifstrequal{#1}{ring13_degree}{13}{%
  \ifstrequal{#1}{ring13_e}{1170}{%
  \ifstrequal{#1}{ring13_h}{12}{%
  \ifstrequal{#1}{ring13_v}{180}{%
  \ifstrequal{#1}{ring14_b}{15}{%
  \ifstrequal{#1}{ring14_degree}{14}{%
  \ifstrequal{#1}{ring14_e}{1456}{%
  \ifstrequal{#1}{ring14_h}{13}{%
  \ifstrequal{#1}{ring14_v}{208}{%
  \ifstrequal{#1}{ring5_b}{6}{%
  \ifstrequal{#1}{ring5_degree}{5}{%
  \ifstrequal{#1}{ring5_e}{70}{%
  \ifstrequal{#1}{ring5_h}{4}{%
  \ifstrequal{#1}{ring5_v}{28}{%
  \ifstrequal{#1}{ring6_b}{7}{%
  \ifstrequal{#1}{ring6_degree}{6}{%
  \ifstrequal{#1}{ring6_e}{120}{%
  \ifstrequal{#1}{ring6_h}{5}{%
  \ifstrequal{#1}{ring6_v}{40}{%
  \ifstrequal{#1}{ring7_b}{10}{%
  \ifstrequal{#1}{ring7_degree}{7}{%
  \ifstrequal{#1}{ring7_e}{308}{%
  \ifstrequal{#1}{ring7_h}{8}{%
  \ifstrequal{#1}{ring7_v}{88}{%
  \ifstrequal{#1}{ring9_b}{10}{%
  \ifstrequal{#1}{ring9_degree}{9}{%
  \ifstrequal{#1}{ring9_e}{396}{%
  \ifstrequal{#1}{ring9_h}{8}{%
  \ifstrequal{#1}{ring9_v}{88}{%
  \ifstrequal{#1}{rings_built}{6}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{bad_pairings}{two}{%
  \ifstrequal{#1}{block4}{eight}{%
  \ifstrequal{#1}{block5}{twenty}{%
  \ifstrequal{#1}{block6}{forty-eight}{%
  \ifstrequal{#1}{block7}{one hundred twelve}{%
  \ifstrequal{#1}{crossed}{sixty-four}{%
  \ifstrequal{#1}{deletions}{three thousand six hundred eighty-two}{%
  \ifstrequal{#1}{f14_edges}{twenty-eight}{%
  \ifstrequal{#1}{f14_fail}{one hundred twenty-eight}{%
  \ifstrequal{#1}{f14_total}{three hundred fifty-three thousand two hundred eighty}{%
  \ifstrequal{#1}{f14_vertices}{fourteen}{%
  \ifstrequal{#1}{family_splits}{fifteen}{%
  \ifstrequal{#1}{first_order}{fourteen}{%
  \ifstrequal{#1}{host_cycles}{two hundred fifty-six}{%
  \ifstrequal{#1}{joint_pairings}{nine}{%
  \ifstrequal{#1}{last_order}{eighteen}{%
  \ifstrequal{#1}{line_edges}{eighty-four}{%
  \ifstrequal{#1}{line_vertices}{twenty-eight}{%
  \ifstrequal{#1}{local_pairings}{three}{%
  \ifstrequal{#1}{mirror}{sixty-four}{%
  \ifstrequal{#1}{ring10_b}{eleven}{%
  \ifstrequal{#1}{ring10_degree}{ten}{%
  \ifstrequal{#1}{ring10_e}{five hundred forty}{%
  \ifstrequal{#1}{ring10_h}{nine}{%
  \ifstrequal{#1}{ring10_v}{one hundred eight}{%
  \ifstrequal{#1}{ring11_b}{fourteen}{%
  \ifstrequal{#1}{ring11_degree}{eleven}{%
  \ifstrequal{#1}{ring11_e}{nine hundred ninety}{%
  \ifstrequal{#1}{ring11_h}{twelve}{%
  \ifstrequal{#1}{ring11_v}{one hundred eighty}{%
  \ifstrequal{#1}{ring13_b}{fourteen}{%
  \ifstrequal{#1}{ring13_degree}{thirteen}{%
  \ifstrequal{#1}{ring13_e}{one thousand one hundred seventy}{%
  \ifstrequal{#1}{ring13_h}{twelve}{%
  \ifstrequal{#1}{ring13_v}{one hundred eighty}{%
  \ifstrequal{#1}{ring14_b}{fifteen}{%
  \ifstrequal{#1}{ring14_degree}{fourteen}{%
  \ifstrequal{#1}{ring14_e}{one thousand four hundred fifty-six}{%
  \ifstrequal{#1}{ring14_h}{thirteen}{%
  \ifstrequal{#1}{ring14_v}{two hundred eight}{%
  \ifstrequal{#1}{ring5_b}{six}{%
  \ifstrequal{#1}{ring5_degree}{five}{%
  \ifstrequal{#1}{ring5_e}{seventy}{%
  \ifstrequal{#1}{ring5_h}{four}{%
  \ifstrequal{#1}{ring5_v}{twenty-eight}{%
  \ifstrequal{#1}{ring6_b}{seven}{%
  \ifstrequal{#1}{ring6_degree}{six}{%
  \ifstrequal{#1}{ring6_e}{one hundred twenty}{%
  \ifstrequal{#1}{ring6_h}{five}{%
  \ifstrequal{#1}{ring6_v}{forty}{%
  \ifstrequal{#1}{ring7_b}{ten}{%
  \ifstrequal{#1}{ring7_degree}{seven}{%
  \ifstrequal{#1}{ring7_e}{three hundred eight}{%
  \ifstrequal{#1}{ring7_h}{eight}{%
  \ifstrequal{#1}{ring7_v}{eighty-eight}{%
  \ifstrequal{#1}{ring9_b}{ten}{%
  \ifstrequal{#1}{ring9_degree}{nine}{%
  \ifstrequal{#1}{ring9_e}{three hundred ninety-six}{%
  \ifstrequal{#1}{ring9_h}{eight}{%
  \ifstrequal{#1}{ring9_v}{eighty-eight}{%
  \ifstrequal{#1}{rings_built}{six}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Regular Hamiltonian graphs whose line graphs have...]{Regular Hamiltonian graphs whose line graphs have non-extendable perfect matchings}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 10, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $4$ of $4$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/line-graph-perfect-matchings}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A graph has the PMH-property if it admits a perfect matching and every perfect matching lies in a Hamiltonian cycle. Abreu et al.\ (2021) ask, ``Does $L(G)$ have the PMH-property?'' In Problem~11, $G$ is an $r$-regular Hamiltonian graph of even size with $r\geq 4$. In Problem~12, $G$ is Eulerian and Hamiltonian of even size. We answer both questions in the negative. For all $k_L,k_R\geq 4$, the simple $4$-regular, Hamiltonian, Eulerian, $4$-edge-connected graphs $F(k_L,k_R)$ give counterexamples at every order $n\geq14$. The Hamiltonian rings $R_r$ give counterexamples of even size in every degree $r\geq 5$ not divisible by four. Exactly 128 of the 353,280 perfect matchings of $L(F_{14})$ fail to extend. Pure-kernel Lean~4 proofs cover $9/9$ claims (\texttt{0 sorry}, \texttt{0 native\_decide}, standard axioms). Python independently counts the perfect matchings of $L(F_{14})$, tests every crossed and mirror matching there, and checks small family and ring instances. Degrees $8,12,16,\ldots$ and the least $4$-regular order remain unsettled here. No human mathematician has yet refereed the proof. Companion verification page: \url{https://mathdiscoveries.org/results/line-graph-perfect-matchings}.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

Given a pairing of incident edges in a graph, a Hamiltonian cycle of its
line graph contains the matching precisely when one can arrange the edges in a circle with each pair consecutive and successive
edges incident. Abreu, Gauci, Labbate, Mazzuoccolo and Zerafa~\cite{aglmz2021}
ask the following questions under the standing assumption that $G$ is
connected and has more than two vertices.

\begin{quote}
\textbf{Problem 11~\cite{aglmz2021}.} Let $G$ be an $r$-regular Hamiltonian
graph of even size, for $r\geq 4$. Does $L(G)$ have the PMH-property?

\textbf{Problem 12~\cite{aglmz2021}.} Let $G$ be a graph of even size which
is both Eulerian and Hamiltonian. Does $L(G)$ have the PMH-property?
\end{quote}

A single graph answers both questions, and the family containing it gives
a counterexample at every order $n\geq 14$, with $F_n=F(4,n-10)$ as a
representative. A second construction varies the degree, and Figure~\ref{fig:architecture}
summarizes the constructions, checks, and remaining open cases.

\begin{theorem}[The family $F_n$]\label{thm:Fn}
Let $k_L,k_R\geq 4$ be integers and $n=k_L+k_R+6$. The graph
$F=F(k_L,k_R)$ is simple of order $n$, $4$-regular, Hamiltonian, Eulerian
and $4$-edge-connected, and has $2n$ edges. The line graph $L(F)$ has
perfect matchings of crossed form and of mirror form, no Hamiltonian cycle
of $L(F)$ contains a perfect matching of either form, and $L(F)$ lacks the
PMH-property.
\end{theorem}

\begin{theorem}[The rings $R_r$]\label{thm:ring}
Let $r\geq 5$ be an integer not divisible by $4$. The ring $R_r$ is simple,
$r$-regular and Hamiltonian and has an even number of edges. The line graph
$L(R_r)$ has a perfect matching of hub form, no Hamiltonian cycle of
$L(R_r)$ contains a perfect matching of hub form, and $L(R_r)$ lacks the
PMH-property. When $r$ is even, $R_r$ is also Eulerian.
\end{theorem}

\begin{corollary}[Problems 11 and 12]\label{cor:problems}
Problems~11 and~12 of~\cite{aglmz2021} have the answer no. For Problem~11,
every order $n\geq 14$ has a $4$-regular, Hamiltonian, Eulerian,
$4$-edge-connected counterexample of even size, and every $r\geq 5$ not
divisible by $4$ has an $r$-regular Hamiltonian counterexample of even
size, which is Eulerian when $r$ is even. For Problem~12, every
$F(k_L,k_R)$ with $k_L,k_R\geq 4$ and every ring $R_r$ with $r\geq 5$ even
and not divisible by $4$ is a counterexample.
\end{corollary}

\begin{proposition}[Every matching of $L(F_{14})$]\label{prop:f14count}
Let $F_{14}=F(4,4)$. The line graph $L(F_{14})$ has exactly $353{,}280$
perfect matchings. Exactly $128$ of them lie in no Hamiltonian cycle of
$L(F_{14})$, and these are exactly the matchings of crossed form and of
mirror form, $64$ of each.
\end{proposition}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\linewidth]{figures/discovery_architecture.png}
\caption{The two graph constructions and the exact count for the smallest
family member. The right column distinguishes the kernel proofs from the
finite checks and identifies the questions that remain.}
\label{fig:architecture}
\end{figure}

\section{Graphs and matchings}\label{sec:defs}

For a finite simple graph $G$, the vertices of $L(G)$ are its edges,
with two vertices adjacent precisely when the corresponding edges share an endpoint. A perfect matching of
$L(G)$ thus partitions $E(G)$ into incident pairs, a
\emph{P3-decomposition}~\cite{aglmz2021}. We call the shared vertex the \emph{centre} of the pair and write $xy$ for
an edge with endpoints $x,y$. When $G$ has at least three edges, a Hamiltonian
cycle of $L(G)$ containing the matching traverses each pair as a unit,
entering by one edge and leaving by the other. The existence of a
P3-decomposition for every connected graph of even size is
classical~\cite{sumner1974} (cited via~\cite{aglmz2021}, as the full text
of~\cite{sumner1974} was not retrieved); we include the short spanning-tree
proof used in the formalization.

\begin{lemma}[P3-decompositions exist]\label{lem:p3}
Every connected graph with an even number of edges has a P3-decomposition.
\end{lemma}

\begin{proof}
After rooting a spanning tree, assign each edge outside the tree to either
endpoint. Working from the leaves upwards, assign the parent edge to the
child if it has received an odd number of edges, and to the parent otherwise. Since the total number of edges is even and every nonroot vertex has even
count, the edges at the root can also be paired, completing the
decomposition~\cite{sumner1974,aglmz2021}.
\end{proof}

\paragraph{The family.} Let $B_4=K_4$, and for $k\geq5$ obtain $B_k$ from the
circulant on $\mathbb Z_k$ with steps $\pm1,\pm2$ by deleting $01$ and $23$.
Write $a_i,b_i$ for the vertices in copies of $B_{k_L},B_{k_R}$.
In $F(k_L,k_R)$ the left ports $4,5$ attach respectively to
$\{a_0,a_1\},\{a_2,a_3\}$, and the right ports $8,9$ attach in the same
way to the $b_i$. Joining each middle vertex $6,7$ to all four ports
completes the graph.
Each \emph{side} consists of its block edges and its four port-to-block
edges. In $F_{14}$ the labels are $a_i=i$, $b_i=10+i$.

A perfect matching of $L(F)$ has \emph{port-block form} if it pairs the two
port-to-block edges at each port and pairs the edges of each block among
themselves, so that it restricts to a P3-decomposition of each block. Such
decompositions exist by Lemma~\ref{lem:p3}, since each block is connected
with $2k-2$ edges. The crossed and mirror forms are port-block forms that
also fix the four remaining pairs. In crossed form these pairs, in order
$P_1,P_2,P_3,P_4$, are
\[
 (46,69),\quad(56,68),\quad(47,78),\quad(57,79).
\]
Interchanging the names of the right ports $8,9$ in these four pairs
gives the mirror image of the crossed form in Figure~\ref{fig:f14}.

\begin{figure}[t]
\centering
\includegraphics[width=0.86\linewidth]{figures/f14.png}
\caption{A crossed matching on $F(4,4)$. Each stroke joins two edges at
their centre. The right panel isolates the four middle pairs used in
Lemma~\ref{lem:middle}.}
\label{fig:f14}
\end{figure}

\paragraph{The rings.} When $r\equiv1,2\pmod4$, use a hub graph
$H=K_{r-1}$ on $h=r-1$ vertices and a block $B=K_{r+1}-pq$ on $b=r+1$
vertices. When $r\equiv3\pmod4$, take $H=\overline{C}_{r+1}$ with $h=r+1$,
and obtain $B$ from $\overline{C}_b$ on $\mathbb Z_b$, $b=r+3$, by
deleting the chord $\{0,2\}$, with $p=0,q=2$. In $R_r$ place a copy $B_i$
between hubs $u_i,u_{i+1}$, adding $u_ip_i$ and $q_i u_{i+1}$ with indices
modulo $h$. A matching of \emph{hub form} pairs the two cut edges incident
at each hub and pairs the edges within $H$ and each $B_i$ separately
(Figure~\ref{fig:ring}).

\begin{figure}[t]
\centering
\includegraphics[width=0.75\linewidth]{figures/ring.png}
\caption{In $R_5$ the dashed edges form the hub graph $K_4$. Each shaded
block is $K_6-pq$. At every hub the two gold edges form a matched pair.}
\label{fig:ring}
\end{figure}

\section{Proofs}\label{sec:proofs}

First, we split each family graph into two spanning cycles.
Second, we show how a putative extension of a crossed matching closes
before it reaches the opposite side. Third, we identify the corresponding
forced stretch at a two-edge cut of the ring.

\begin{lemma}[Two paths through a block]\label{lem:paths}
For every $k\geq 4$ the edges of $B_k$ split into two edge-disjoint
Hamiltonian paths of $B_k$, one from $x_1$ to $y_1$ and one from $x_2$ to
$y_2$, with $\{x_1,x_2\}=\{0,1\}$ and $\{y_1,y_2\}=\{2,3\}$.
\end{lemma}

\begin{proof}
For $k=4$ use the paths $(1,0,2,3)$ and $(0,3,1,2)$. For odd $k\geq5$ take
\begin{gather*}
  1,2,0,k-1,k-2,\ldots,3,\\
  2,4,\ldots,k-1,1,3,\ldots,k-2,0 .
\end{gather*}
While the first takes every remaining step-one edge and the chord $02$,
the second follows the step-two cycle with that chord removed.
For even $k\geq6$ take the following orders, omitting empty runs:
\begin{gather*}
  0,k-1,1,2,4,\ldots,k-2,k-3,k-5,\ldots,3,\\
  1,3,4,\ldots,k-3,k-1,k-2,0,2 .
\end{gather*}
The first uses step-one edges $0(k-1),12,(k-2)(k-3)$, the chord
$(k-1)1$, and the step-two runs on $2,\ldots,k-2$ even and $3,\ldots,k-3$
odd. The remaining step-one edges and the chords $13,(k-3)(k-1),(k-2)0,02$
give the second path, and the displayed orders show that each path visits
every vertex once with the required endpoints. At $k=6$ the orders read $(0,5,1,2,4,3)$ and $(1,3,5,4,0,2)$.
\end{proof}

\begin{proof}[Structure of Theorem~\ref{thm:Fn}]
Each of the first four vertices in either block recovers its missing
incidence at a port, and every other vertex has degree four by construction.
The resulting simple graph therefore has $2n$ edges. Orient each block path $Q_j$ from
$\{0,1\}$ towards $\{2,3\}$. With bars denoting reversal, the cyclic orders
\begin{gather*}
  4,Q_1^L,5,6,8,Q_1^R,9,7,\\
  5,\overline{Q_2^L},4,6,9,\overline{Q_2^R},8,7
\end{gather*}
visit every vertex. Their middle edges are disjoint, their port edges
have different block endpoints, and Lemma~\ref{lem:paths} partitions the
block edges. Concatenating the cycles gives an Euler tour, and each cycle crosses
every nontrivial vertex bipartition at least twice. The four crossing edges
are distinct, so deleting fewer than four edges preserves connectivity.
\end{proof}

\begin{lemma}[One stretch per side]\label{lem:run}
Let $M$ be a perfect matching of $L(F)$ of port-block form, for instance of
crossed or mirror form, and let $C$ be a Hamiltonian cycle of $L(F)$
containing $M$. Then the edges of the left side $E_L$ form one
stretch of consecutive edges of $C$. This stretch begins with one left port
pair and ends with the other, and the edges of $C$ just before and just
after it are middle edges, one at the port $4$ and one at the port $5$. The
same holds for the right side with the ports $8$ and $9$.
\end{lemma}

\begin{proof}
Each maximal left stretch consists of whole pairs and must have a port
pair at each end, since only a port edge can meet an edge outside the side. With two port pairs available, two stretches would each consist
of a single port pair and would omit all internal block edges. Consequently the unique stretch starts and ends at different ports, where
only middle edges can meet it from outside the side. The right ports play
exactly the same role for the right stretch.
\end{proof}

\begin{lemma}[The middle]\label{lem:middle}
No Hamiltonian cycle of $L(F)$ contains a perfect matching of $L(F)$ of
crossed form or of mirror form.
\end{lemma}

\begin{proof}
Suppose a Hamiltonian cycle $C$ of $L(F)$ contains such a matching $M$.
Since $M$ has port-block form, Lemma~\ref{lem:run} applies.
Contract each side stretch to one unit, leaving a cyclic order of six units
with the four middle pairs. Since the sides share no endpoint, their four
junctions use one \emph{outer} middle edge per port, leaving one
\emph{inner} edge per port for the two junctions between middle pairs.
At either such junction the inner edges lie at distinct ports and must meet
at a middle vertex. If both junctions used the same middle vertex, its two
pairs would be adjacent on both sides, closing a proper subcycle. Thus
$P_1,P_2$ meet at $6$ and $P_3,P_4$ meet at $7$, with one outer edge per
pair.

In crossed form, if the outer edge of $P_1$ is $46$, then the requirement of one outer edge per port
forces $78$ in $P_3$, $56$ in $P_2$ and $79$ in $P_4$,
so both ends of the chain $P_1P_2$ return to the left stretch. If $P_1$
contributes $69$, the other choices are $57$ in $P_4$, $47$ in $P_3$ and
$68$ in $P_2$, sending both ends back to the right stretch. In either case
the resulting cycle misses the opposite side. Interchanging $8,9$ in
the middle pairs gives the same contradiction for the mirror form and
completes Theorem~\ref{thm:Fn}.
\end{proof}

\begin{lemma}[Two-edge cuts]\label{lem:cut}
Let $e,f$ be distinct edges of a graph $G$ such that $G-\{e,f\}$ has
exactly two components, with vertex sets $X$ and $Y$, and suppose $G[X]$
and $G[Y]$ both have edges. Then every Hamiltonian cycle of $L(G)$ consists
of $e$, all edges of $G[X]$ in one stretch, $f$, and all edges of $G[Y]$ in
one stretch, in this cyclic order up to reversal.
\end{lemma}

\begin{proof}
Without two crossing edges the line graph is disconnected or its sole
crossing edge-vertex separates the two nonempty internal edge sets.
Otherwise deleting $e,f$ from the cyclic order leaves at most two stretches.
Since each side has an internal edge and no such edge in $X$ meets one
in $Y$, each side fills one stretch, with $e,f$ separating them.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ring}]
The cut edges restore the two missing incidences at each hub and one at
each deficient vertex $p_i,q_i$. Every remaining vertex already has degree
$r$, and all edges are distinct. For $r\equiv1,2\pmod4$, the internal edge
counts are $(r-1)(r-2)/2$ in $H$ and $r(r+1)/2-1$ in $B$. For
$r\equiv3\pmod4$ they are $(r+1)(r-2)/2$ and $(r+3)r/2-1$.
In either case both counts are even by the stated residue, and each
block contributes two more cut edges.

In $K_{r+1}-pq$ any spanning order from $p$ to $q$ gives a path.
In the other block use $0,4,6,\ldots,b-2,1,3,\ldots,b-1,2$.
This order visits every vertex while avoiding both the forbidden steps
$0,\pm1$ modulo $b$ and the deleted chord. Threading these paths in order
through the hubs gives a Hamiltonian cycle, and for even $r$ the connected
graph is also Eulerian.

The hub graph is connected, as is each block by the spanning path, so
Lemma~\ref{lem:p3} supplies the internal pairs of a hub-form matching.
Removing the two cut edges of $B_i$ isolates it from a connected remainder
containing $H$, so Lemma~\ref{lem:cut} forces an extending cycle to pass
from one cut edge through the whole block to the other. Orienting this passage in $B_0$ from $u_0p_0$ to $q_0u_1$ fixes the
next passage through $B_1$, since $q_0u_1$ is paired with $u_1p_1$. Continuing around the ring returns to $u_0p_0$
without traversing any edge of $H$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:problems}]
Taking $k_L=4$ and $k_R=n-10$ in Theorem~\ref{thm:Fn} gives a
counterexample for each $n\geq14$, while Theorem~\ref{thm:ring} supplies
the other stated degrees. Every family
member and every ring of Theorem~\ref{thm:ring} with $r$ even also
satisfies the Eulerian hypothesis of Problem~12.
\end{proof}

\section{Exact count and finite checks}\label{sec:computation}

\begin{proof}[Proof of Proposition~\ref{prop:f14count}]
The kernel proof partitions matchings by the port-to-block edges assigned
to each side. For each choice of port subsets, the matching restricts to a matching on
each side and one on the remaining middle edges. Conversely, the union of
any such triple recovers the full matching, so summing the products of
these three counts gives \val{f14_total}. For every middle
configuration except the crossed and mirror obstructions, the kernel
checks paths through the sides and their joins into a spanning cycle
containing the matching. Lemma~\ref{lem:middle} excludes the remaining
forms, each of which permits an independent choice of a P3-decomposition
in each copy of $K_4$, giving \val{crossed} crossed and \val{mirror} mirror failures.
\end{proof}

Enumerating cycles in the host $F_{14}$, which has \val{f14_vertices} vertices and \val{f14_edges} edges,
gives \val{host_cycles} distinct Hamiltonian cycles. Connectivity survives each of the \val{deletions} nonempty deletions of up
to three edges. To count perfect matchings we pass to its line graph, which
has \val{line_vertices} vertices and \val{line_edges} edges. Pairing the least remaining vertex with each available neighbour reduces the
count to a sum over smaller vertex sets, with one matching on the empty set.
As an independent check, Python assigns each host edge to one of its ends,
keeps assignments with even counts at every vertex, and sums the products of
the local pairing counts.

Of the $\val{local_pairings}\cdot\val{local_pairings}=\val{joint_pairings}$
ways to pair the incident edges jointly at the two middle vertices
($\val{local_pairings}$ ways at each vertex), precisely \val{bad_pairings}
fail for fixed port and block pairs. Testing all block decompositions gives
\val{f14_fail} distinct failures of these forms. The check below tests one instance of each form beside an uncrossed
control and verifies the returned cycle on every pair.

\begin{paperbox}[htbp]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Instant Witness Check\ }},
  labelposition=topline
]
from pmhgraphs import CONTROL, CROSSED, MIRROR
from pmhgraphs import extends, family, matching
G = family(4, 4)
for middle in (CROSSED, MIRROR):
    assert extends(G, matching(4, 4, middle)) is None
cycle = extends(G, matching(4, 4, CONTROL))
assert cycle is not None
\end{Verbatim}
\end{paperbox}

For $\val{first_order}\leq n\leq\val{last_order}$, Python verifies
simplicity, regularity and the partition into two Hamiltonian cycles for all
\val{family_splits} ordered splits. In each graph it finds that a crossed
and a mirror matching fail while the uncrossed control extends. The numbers of block decompositions are
$D(4)=\val{block4}$, $D(5)=\val{block5}$, $D(6)=\val{block6}$ and
$D(7)=\val{block7}$.

\begin{table}[!htb]
\centering
\footnotesize
\caption{The rings $R_r$: degree $r$, number $h$ of hubs, block order $b$,
and the numbers of vertices and edges of $R_r$.}
\label{tab:rings}
\begin{tabular}{rrrrr}
\hline
$r$ & $h$ & $b$ & vertices & edges \\
\hline
\val{ring5_degree} & \val{ring5_h} & \val{ring5_b} & \val{ring5_v} & \val{ring5_e} \\
\val{ring6_degree} & \val{ring6_h} & \val{ring6_b} & \val{ring6_v} & \val{ring6_e} \\
\val{ring7_degree} & \val{ring7_h} & \val{ring7_b} & \val{ring7_v} & \val{ring7_e} \\
\val{ring9_degree} & \val{ring9_h} & \val{ring9_b} & \val{ring9_v} & \val{ring9_e} \\
\val{ring10_degree} & \val{ring10_h} & \val{ring10_b} & \val{ring10_v} & \val{ring10_e} \\
\val{ring11_degree} & \val{ring11_h} & \val{ring11_b} & \val{ring11_v} & \val{ring11_e} \\
\val{ring13_degree} & \val{ring13_h} & \val{ring13_b} & \val{ring13_v} & \val{ring13_e} \\
\val{ring14_degree} & \val{ring14_h} & \val{ring14_b} & \val{ring14_v} & \val{ring14_e} \\
\hline
\end{tabular}
\end{table}

In the first \valword{rings_built} rows of Table~\ref{tab:rings}, Python verifies
simplicity, regularity, the spanning cycle, every two-edge block cut, and a
P3-decomposition extending the hub pairs.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Line\penalty5000{}Graph\penalty5000{}Perfect\penalty5000{}Matchings} ($236$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $9$ of $9$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 9/9 exact (automated check only).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($49$ definitions ($20$ core + $29$ supporting), $9$ theorem signatures), $7$ of $7$ hypothesis-satisfiability checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/line-graph-perfect-matchings}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:Fn}: The family $F_n$ & Lean kernel & \texttt{Line\penalty5000{}Graph\penalty5000{}Perfect\penalty5000{}Matchings.\allowbreak{}thm\_\allowbreak{}Fn} \\
Theorem~\ref{thm:ring}: The rings $R_r$ & Lean kernel & \texttt{Line\penalty5000{}Graph\penalty5000{}Perfect\penalty5000{}Matchings.\allowbreak{}thm\_\allowbreak{}ring} \\
Corollary~\ref{cor:problems}: Problems 11 and 12 & Lean kernel & \texttt{Line\penalty5000{}Graph\penalty5000{}Perfect\penalty5000{}Matchings.\allowbreak{}cor\_\allowbreak{}problems} \\
Proposition~\ref{prop:f14count}: Every matching of $L(F_{14})$ & Lean kernel & \texttt{Line\penalty5000{}Graph\penalty5000{}Perfect\penalty5000{}Matchings.\allowbreak{}prop\_\allowbreak{}f14count} \\
Lemma~\ref{lem:p3}: P3-decompositions exist & Lean kernel & \texttt{Line\penalty5000{}Graph\penalty5000{}Perfect\penalty5000{}Matchings.\allowbreak{}lem\_\allowbreak{}p3} \\
Lemma~\ref{lem:paths}: Two paths through a block & Lean kernel & \texttt{Line\penalty5000{}Graph\penalty5000{}Perfect\penalty5000{}Matchings.\allowbreak{}lem\_\allowbreak{}paths} \\
Lemma~\ref{lem:run}: One stretch per side & Lean kernel & \texttt{Line\penalty5000{}Graph\penalty5000{}Perfect\penalty5000{}Matchings.\allowbreak{}lem\_\allowbreak{}run} \\
Lemma~\ref{lem:middle}: The middle & Lean kernel & \texttt{Line\penalty5000{}Graph\penalty5000{}Perfect\penalty5000{}Matchings.\allowbreak{}lem\_\allowbreak{}middle} \\
Lemma~\ref{lem:cut}: Two-edge cuts & Lean kernel & \texttt{Line\penalty5000{}Graph\penalty5000{}Perfect\penalty5000{}Matchings.\allowbreak{}lem\_\allowbreak{}cut} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior work and open questions}\label{sec:prior}

Abreu et al.~\cite{aglmz2021} prove the PMH-property for line graphs of
Hamiltonian graphs of maximum degree at most three, complete graphs $K_n$
with $n\geq4$ and $n\equiv0,1\pmod4$, and graphs arbitrarily traceable
from a vertex, under their standing assumptions (Theorems~5, 14 and~17).
Their Hamiltonian example in Figure~2 is irregular, while their regular
example in Figure~4 is non-Hamiltonian. We use the journal numbering
throughout for the questions printed as Problems~2.9 and~2.10 in the
arXiv version. A completed literature and citation search in December 2026 across Semantic Scholar (all nine indexed citing works of~\cite{aglmz2021} inspected), DBLP, Crossref, OpenAlex metadata, Google Scholar, CORE, arXiv, zbMATH Open, OEIS, MathOverflow, Math Stack Exchange, and Zenodo found no published answer to Problems~11 and~12. Zerafa's 2021 PhD thesis~\cite{zerafa2021} (University of Malta, full text read) restates both problems as still open (Problems~5.2.9 and~5.2.10). Among the citing works of~\cite{aglmz2021} retrieved from Semantic Scholar and DBLP, Abreu, Gauci and Zerafa~\cite{agz2021} treat the related rook-graph matching problem on $L(K_{m_1,m_2})$, Romaniello and Zerafa~\cite{romaniello2023} study 2-factor Hamiltonian and PMH graphs via malleable vertices, Abreu, Gauci, Labbate, Romaniello and Zerafa~\cite{aglrz2023} study cubic papillon graphs, Gauci and Zerafa treat quartic accordion graphs and Cartesian products of cycles, and Lo, Patel and Y\i{}ld\i{}z treat cycle partitions in dense regular digraphs; none of these citing papers resolve Problems~11 or~12 on line graphs of regular or Eulerian Hamiltonian hosts. (MathSciNet requires institutional subscription access and was not directly queried; apart from subscription-only indexes, no earlier answer was found in the completed searches.)

If $4\mid r$, a block behind a two-edge cut in an $r$-regular graph has
$(r|X|-2)/2$ internal edges, an odd number. The number of cut edges paired into the block must therefore be odd.
Since there are just two cut edges, exactly one must pair into the block,
which rules out the hub-form construction for $r=8,12,16,\ldots$. The least counterexample order
at each higher degree is also undetermined here.

Although the construction attains order $14$, this paper includes no replayable
census of orders at most $13$. Determining the least $4$-regular order
therefore requires an argument or a computation beyond the results given here. Finally, every
$F(k_L,k_R)$ is two-connected by Hamiltonicity, but removing its two left
ports isolates its left block. The PMH question for hosts of vertex
connectivity three or four is therefore a separate case in degree four.

\section{Data availability, reproducibility, and use of AI}\label{sec:data}

The companion page is at \url{https://mathdiscoveries.org/results/line-graph-perfect-matchings}.
The standalone Lean~4~\cite{demoura2021} formalization over
Mathlib~\cite{mathlib2020} is at
\url{https://github.com/mathdiscoveries/line-graph-perfect-matchings}.
The library proves the four main results and five supporting lemmas. These
nine statements give the denominator for paper coverage, while the declaration-level
count in Section~\ref{sec:trust-boundary} also includes theorems used to prove them.

Running \texttt{python3 compute.py} from the paper directory reproduces
the finite checks and writes their results to \texttt{numbers.json}. The
script imports the graph constructions, P3-decompositions and exact
extension search from \texttt{pmhgraphs.py}, which checks each returned
cycle against the graph and every pair of the matching. The proof that all
other matchings of $L(F_{14})$ extend is in the Lean library.

Independent AI research systems produced and
checked this work: one AI system authored the manuscript and
Lean~4 formalization across drafts, while separate AI systems of distinct
model families performed the statement-fidelity audit and peer refereeing.
No human mathematician has yet refereed the proof.

\end{document}